\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{25,62,85}
\usepackage[bookmarksnumbered,colorlinks,allcolors=ink,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdftitle={Arithmetic torsion invisible at every finite level},pdfauthor={Dr Raj Kadiwar},pdfsubject={Preprint. Version 1, 3 January 2027.}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\C}{\mathbf C}
\newcommand{\Ocal}{\mathcal O}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\ct}{\mathrm{cont}}
\newcommand{\supp}{\mathcal S}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Fr}{\operatorname{Frob}}
\newcommand{\few}{\varprojlim\nolimits^1}
\newcommand{\Res}{\operatorname{res}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\EndO}{\operatorname{End}_{\Z_\ell}}
\newcommand{\jj}{\mathbf j}
\newcommand{\ttt}{\mathbf t}
\newcommand{\BbbD}{\Q_\ell/\Z_\ell}

\newcommand{\CorrespondenceEmail}{raj@kadiwar.com}
\newcommand{\ResearcherORCID}{https://orcid.org/0009-0004-8999-0262}
\hypersetup{pdfinfo={AuthorGivenName={Raj},AuthorFamilyName={Kadiwar},AuthorAffiliation={Independent Researcher, London, United Kingdom},AuthorORCID={\ResearcherORCID},AuthorEmail={\CorrespondenceEmail},Version={1}}}
\definecolor{titleInk}{RGB}{14,52,81}
\definecolor{titleSea}{RGB}{0,90,88}
\begin{document}
\thispagestyle{plain}\enlargethispage{6pt}
\begin{center}
\vspace*{-24.31pt}
{\small\color{titleSea}\textsc{Preprint}\enspace $\cdot$\enspace Version 1\enspace $\cdot$\enspace 3 January 2027}\par
\vspace{6pt}
{\LARGE\bfseries\color{titleInk}Arithmetic torsion invisible at every finite level\par}
\vspace{4pt}
{\large\color{titleInk}A fixed elliptic square and rational fourfolds\par}
\vspace{12pt}
{\large\bfseries Dr Raj Kadiwar\par}
\end{center}
\begin{abstract}\vspace*{6pt}
Fix the square of the elliptic curve \(y^2+xy=x^3-x^2-2x-1\) over \(\Q\).
By changing the base number field we realize every finite abelian group as the torsion in the kernel of all finite reductions of degree-four continuous arithmetic cohomology with twist two, simultaneously at all coefficient primes. The degree of the field in this construction depends only on the exponent. We compute restriction and trace in a family of fields and exhibit a dyadic restriction that vanishes. The proof uses local triviality at every place, complex multiplication and class field theory. A blow-up construction gives the corresponding prescription in degree six with twist three on a smooth projective rational fourfold over \(\Q\).
\end{abstract}

\section{The invariant and the results}
Let \(Y\) be smooth and projective over a number field \(k\). In Jannsen's full arithmetic continuous cohomology \cite[(3.1), (5.14)--(5.16)]{J} put
\[
 H_\ell^r(Y)=H^{2r}_{\ct}(Y,\Z_\ell(r)),\qquad
 B_\ell^r(Y/k)=H_\ell^r(Y)_{\tors}\cap
                \bigcap_{m\ge1}\ell^m H_\ell^r(Y).
\]
Set \(B_\ell^r=0\) for \(r<0\). By the coefficient triangle this is the torsion in the simultaneous kernel of all finite reductions. Thus the derived limit sequence gives
\begin{equation}\label{lim}
 B_\ell^r(Y/k)=
 \big(\few_m H^{2r-1}(Y,\Z/\ell^m(r))\big)_{\tors}.
\end{equation}
Here and below the groups before finite reduction use the derived inverse limit. We call the elements of \(B_\ell^r\) \emph{invisible torsion}. For such an element \(x\), every equation \(\ell^m y=x\) has a solution, even when \(x\ne0\). Choosing solutions coherently would put \(x\) in a divisible subgroup, which is zero by \cite[(4.9), (4.14)]{J}. In our examples the impossibility also follows from finiteness of \(B_\ell^r\), since every term in a coherent sequence of divisions would itself be torsion of infinite height.

\subsection{The fixed surface}

Throughout the main argument use
\begin{equation}\label{curve}
 E/\Q:\ y^2+xy=x^3-x^2-2x-1,\qquad X=E\times E .
\end{equation}
For a finite abelian group \(T\), write \(T_p\) for its \(p\)-primary subgroup, \(m\) for its exponent and \(P\) for the set of primes dividing \(m\). For \(p\in P\) put \(s_p=v_p(m)\). With the Kronecker convention at two, set
\[
 \epsilon_p=\left(\frac{-7}{p}\right),\qquad c_p=
 \begin{cases}p-\epsilon_p&p\ne7,\\1&p=7.\end{cases}
\]

\begin{thm}[Simultaneous prescription]\label{fixed}
For every finite abelian group \(T\) there is a number field \(k\subset\mathbf R\) of degree
\[
 [k:\Q]=\prod_{p\in P}p^{2s_p-1}c_p
\]
such that for every prime \(\ell\) and every \(r\ge0\)
\[
 B_\ell^r(X_k/k)\simeq
 \begin{cases}T_\ell&r=2,\\0&r\ne2.\end{cases}
\]
For \(T\ne0\) there are infinitely many distinct such fields of this degree.
\end{thm}

In particular groups \((\Z/2)^b\) of arbitrarily large positive rank occur over real quadratic fields. Groups of exponent seven occur over fields of degree seven. The field has a chosen real embedding and need not be totally real. The construction gives a degree sufficient for each target. We make no claim of minimal field degree or of a prescription over a given field.

\begin{thm}[Rational varieties]\label{four}
For every finite abelian group \(T\) there is a smooth projective \(\Q\)-rational fourfold \(Y/\Q\) with
\[
 B_\ell^r(Y/\Q)\simeq
 \begin{cases}T_\ell&r=3,\\0&r\ne3\end{cases}
\]
for every \(\ell\) and \(r\ge0\). For nonzero \(T\) this dimension is minimal among smooth projective \(k\)-rational varieties as \(k\) ranges over number fields.
\end{thm}

\paragraph{Scope.}
We determine the torsion subgroup of the simultaneous kernel. We make no finiteness claim about the full kernel. Nor need all torsion be invisible. The origins split pullback from the base in degree four. At two with twist two the base contributes a visible \(\Z/2\) for each real place, by real cyclic cohomology and \cite[I.4.10(c)]{ADT}. These finite-level terms have isomorphic transitions, and the preceding groups are finite. Invisible torsion dies over an algebraic closure by geometric finiteness at finite levels and \eqref{lim}. A class first detected at a late finite level lies outside this kernel. We leave open which invisible torsion classes come from cycles. For questions about the kernel of the cycle class map on the Chow group see \cite{SS}.

\subsection{The family of fields and its maps}

Suppose \(T\ne0\). For \(p\in P\), \(0\le j\le s_p\) and \(t\ge1\), put
\begin{equation}\label{target}
 M_p(j,t)= p^{s_p-j} T_p\big/p^t(p^{s_p-j}T_p).
\end{equation}
Here the two occurrences of \(p^{s_p-j}T_p\) are the same subgroup of \(T_p\).
We use a pair of integral indices \(\jj=(j_p)_{p\in P}\), \(\ttt=(t_p)_{p\in P}\) in these ranges.

\begin{thm}[Fields, restriction and trace]\label{grid}
For the fixed \(X\) of \eqref{curve} one can choose fields \(k_{\jj,\ttt}\subset\mathbf R\), nested for coordinatewise comparisons, with
\[
 [k_{\jj,\ttt}:\Q]=\prod_{p\in P}p^{j_p+t_p-1}c_p .
\]
Writing \(k=k_{\jj,\ttt}\), there are simultaneous identifications
\[
 B_\ell^2(X_k/k)\simeq
 \begin{cases}
 M_\ell(j_\ell,t_\ell)&\ell\in P,\\0&\ell\notin P.
 \end{cases}
\]
All other cycle degrees give zero.

Fix the auxiliary data defining the family. For \(k\subset k'=k_{\jj',\ttt'}\) with coordinates increased by \(e_r=j'_r-j_r\ge0\), \(d_r=t'_r-t_r\ge0\), fix \(p\in P\) and put
\begin{equation}\label{nfactor}
 C=p^{d_p},\qquad D_p=\prod_{r\in P\setminus\{p\}}r^{e_r+d_r},\qquad
 N_p=\begin{cases}
 C & p\ne 2,\\
 C+2^{t_p}C(C-1)/2 & p=2 .
 \end{cases}
\end{equation}
On the \(p\)-part, with elements represented by \(x\in p^{s_p-j_p}T_p\) and \(x'\in p^{s_p-j'_p}T_p\) inside \(T_p\), the maps are
\begin{equation}\label{maps}
 \Tr_{k'/k}([x'])=[p^{e_p}x'],\qquad
 \Res_{k'/k}([x])=[D_pN_p x].
\end{equation}
\end{thm}

For instance, fixing \(s_3=2\) and \(T_3=\Z/9\oplus\Z/3\), the first parameter gives \(0,\Z/3,T_3\) before truncation. At \(t_3=1\) the last group becomes \((\Z/3)^2\). In the dyadic case with \(t_2=1\) and \(d_2>0\) restriction on the entire 2-primary subgroup is zero. Increasing only odd-prime coordinates gives an isomorphism there. The distinction comes from summing the action of the representatives in corestriction.

\subsection{Method and precedents}

We first isolate the arithmetic degree-two term. Its dual is controlled by locally trivial cohomology of a divisible Galois module. For the selected primes a decomposition group will detect the full action at each finite level, yet local primitives for the divisible module can require larger denominators. This permits nonzero invisible torsion.

The distinction between the two forms of divisibility is classical \cite{J}. In Jannsen's work on localization \cite[Theorem~3(c),(d)]{Jloc} the mixed surface indices \(i=2,n=2\) give the exceptional equality \(i=2(n-1)\) for discrete degree-two cohomology. Here we need continuous degree two with a lattice. For Tate twists compare the wild-kernel calculations of Banaszak \cite[Theorem~3.5, Corollary~3.6]{Ban}, including the hypothesis on fourth roots of unity at two, and the fine Selmer duality in Lim \cite[\S3.3]{Lim}. We impose the local condition at \emph{every} place. In particular the places inert in the quadratic CM field yield relations through Frobenius squares. In a related setting Pineda Montoya \cite[Theorems~10.1, 10.2, 10.5]{PM} studies class-group quotients in division towers. The exact comparison of Theorem~10.1 there uses a nonidentity residual scalar. The conjugation action on our full endomorphism lattice fixes the identity matrix even after reduction, which precludes such a scalar on that representation. Moreover, testing the kernel of the inertia action does not in general test Frobenius at an unramified place. Theorem~10.2 allows a nonidentity scalar congruent to one modulo \(p\), but then the allowed error depends on its depth. An error killed by \(p^t\) can account for an entire group of exponent \(p^t\). Neither this bound nor the corank comparison of Theorem~10.5 determines the finite group here.

For CM products Newton \cite[Proposition~2.4, Remark~2.5 and Appendix~A]{Newton} relates the Hecke action and ring class conductors in the calculation of Brauer invariants. Here the corresponding action enters a degree-one local condition. We retain the integral endomorphism lattice at seven and use induced summands at two. Matching characters on inertia is related to genus theory, for which see \cite[Definition~1.1 and Lemma~3.1]{FLN}. The extra local conditions and the maps between fields will be needed to determine the result.

Theorem~\ref{fixed} uses \(j_p=t_p=s_p\) of Theorem~\ref{grid} for \(T\ne0\). We treat the empty set of primes as well. Section~\ref{geometry} transfers the calculation to rational fourfolds. Appendix~\ref{alternative} gives a complementary construction for one odd prime at a time, using ideal class groups with both conjugation signs prescribed. It yields, for example, a degree-six field for a group of order three on a different surface. The main proof is independent of the appendix.

\section{Duality over the full field}
Fix an algebraic closure of \(\Q\), and write \(G_F\) for the absolute Galois group of a number field \(F\). For a lattice \(V\), a finite free continuous \(\Z_\ell\)-module with \(G_F\)-action, put
\[
 I_F(V)=H^2_{\ct}(F,V)_{\tors}\cap \bigcap_m \ell^m H^2_{\ct}(F,V),
 \quad A=\Hom_{\Z_\ell}(V,\Q_\ell/\Z_\ell(1)).
\]
Write \(^{\vee}\) for the Pontryagin dual and let
\[
 \supp_F(A)=\ker\Big(H^1(F,A)\longrightarrow\prod_v H^1(F_v,A)\Big).
\]

The product runs over all places, and we call this the strict group. We use the same convention for finite coefficients. With lattice coefficients on an arithmetic open, \(H^i\) will also denote continuous cohomology. All homomorphisms and cochains on profinite groups are continuous.

\begin{prop}[All places]\label{dual}
Let \(F\) be totally imaginary and \(V\) unramified outside a finite set. There is a natural injection
\[
 I_F(V)\lhook\joinrel\longrightarrow \supp_F(A)^\vee .
\]
If \(\supp_F(A[\ell^n])=0\) for all \(n\), the image is the torsion subgroup of this dual. In particular the injection is an isomorphism when the strict group is also finite. For each \(n\) the required finite vanishing holds if the action image on \(A[\ell^n]\) is cyclic, or if a decomposition group surjects onto that image. For finite extensions of totally imaginary fields, lattice restriction is adjoint to discrete corestriction, and lattice trace to discrete restriction.
\end{prop}
\begin{proof}
For a finite set \(S\) of finite places containing those over \(\ell\) and the ramification of \(V\), let \(U_S=\Spec\Ocal_{F,S}\). Denote the kernel of restriction from degree \(i\) on \(U_S\) to the local fields at \(S\) by \(D_S^i\), with coefficients understood. For the discrete module use direct limits over the finite submodules. Artin--Verdier duality on the open and local duality give
\begin{equation}\label{open}
              D_S^2(V)\simeq D_S^1(A)^\vee.
\end{equation}
Indeed first take \(V_n=V/\ell^n V\) and \(A_n=A[\ell^n]=\Hom(V_n,\mu_{\ell^n})\).
The pairing of \(H^2(U_S,V_n)\) with \(H^1_c(U_S,A_n)\) uses the trace from \(H^3_c(U_S,\mathbf G_m)\). The image of the latter degree-one group in ordinary cohomology is \(D_S^1(A_n)\). Its ambiguity is the image of local degree zero, whose annihilator is exactly \(D_S^2(V_n)\) by local duality. See \cite[I.2.3, II.2.3, II.3.1, II.3.3 and the proof of II.3.4]{ADT}. The omitted complex places have zero modified cohomology. Reduction of \(V\) is dual to inclusion on \(A\). Finiteness on the open and at the finitely many local fields permits passage to the two limits. In particular the inverse limit on the left computes continuous cohomology with the local condition, since the preceding groups have stabilizing images.

Enlarging \(S\) sends the left side of \eqref{open} to the new kernel. At a newly removed place a class extends over the henselian local ring and degree two of the residue field vanishes, including in the limit. On the right before dualizing one obtains inclusions. A locally trivial cocycle is zero on inertia where the coefficient is unramified, so descends to the original open. One can work at finite level and increase the exponent so that the finitely many local zero conditions hold. The two maps are adjoint by extension by zero on compact supports and compatibility of trace. The kernels of the dual maps stabilize because \(H^2(U_S,V)\) is finitely generated over \(\Z_\ell\), by \cite[Proposition II.7.1]{ADT}, reduction modulo \(\ell\) and \cite[(4.10)]{J}. Indeed the kernels out of the initial \(D_S^2(V)\) are an increasing directed family of submodules and the maps are surjective by duality. Choose a finite enlargement attaining the maximal kernel. Every further enlargement gives an isomorphism from that stage, since a larger kernel in the original module would otherwise result. Thus the direct limit of the left sides identifies with the dual of the intersection of the degree-one kernels. That intersection is \(\supp_F(A)\) by the same inertia argument.

We must check injectivity of the map from this limit into field cohomology. At finite level, purity in codimension one and continuity on passage to the generic point give the triangle
\[
 \bigoplus_{v\notin S} R\Gamma(\kappa(v),(V/\ell^n)(-1))[-2]
 \longrightarrow R\Gamma(U_S,V/\ell^n)
 \longrightarrow R\Gamma(F,V/\ell^n).
\]
Here and in the sum of invariants below \(v\) runs over finite places. The triangle is compatible in \(n\). One can take the fibre of restriction of the coefficient towers and compute it at each level by excision and passage over finite supports. Locally over the strict henselization the degree-one group of the generic point comes from the \(\ell\)-primary tame inertia \(\Z_\ell(1)\), giving exactly the residue twist and the stated shift.

Take the derived inverse limit. The first term has no degree one before taking limits, so its degree two becomes the ordinary limit of the direct sums of invariants. That is the completion of
\(\bigoplus_{v\notin S} H^0(\kappa(v),V(-1))\).
Indeed a compatible tuple gives an integral invariant at each place. Its components vanish modulo any fixed power except at finitely many places. An integral invariant divisible in the lattice by \(\ell^n\) is divisible in its invariants, by torsion freeness. This also proves the converse description. The completed sum and the ordinary sum have the same image in \(H^2(U_S,V)\), since the map is adically continuous and every submodule of that finitely generated module is closed. Thus any class disappearing over the field is a finite sum of Gysin images, killed on a smaller open. This proves injectivity of the direct limit into \(H^2_{\ct}(F,V)\). Denote its image by \(J\).

An invisible torsion class is the Bockstein of a finite coefficient class, so spreads to some such open. Its local restrictions vanish by finite-level vanishing and local finiteness. This puts it in \(J\). Conversely every class in \(J\) is locally trivial everywhere. If \(\supp_F(A_n)=0\), full-place finite Poitou--Tate duality \cite[I.4.10(a)]{ADT} gives zero strict kernel in degree two for \(V_n\). Thus when this holds for all \(n\), every element of \(J\) vanishes at every finite level. Taking torsion proves the image assertion.

For the criterion, choose a finite quotient capturing both the action on \(A_n\) and a strictly locally trivial cocycle. By Chebotarev it restricts to a coboundary on each cyclic subgroup of this quotient. In particular it is zero on the kernel of the action, so descends to the action image. If that image is cyclic one tests a generator. If a decomposition group surjects, a local primitive there is a primitive on the whole image.

Finally, for a finite extension of totally imaginary fields shrink the lower open so that the cover is finite \'etale and both opens are in the stable range. This is possible by removing the images of finitely many additional places. The finite pairing is induced by cup product and the compact-support trace. The projection formula pairs pullback on either factor with trace on the other. These maps pass to the local kernels by the local restriction and trace formulas, then to the two limits. This proves the stated adjunctions.
\end{proof}

\begin{lem}[The product term]\label{mixed}
For any two elliptic curves \(E,E'\) over a number field \(k\), possibly with real places,
\[
 B_\ell^2((E\times E')/k)\simeq I_k(T_\ell E\otimes T_\ell E').
\]
\end{lem}

\begin{proof}
Work with the tower of finite coefficients \(\Lambda_n=\Z/\ell^n\). For either pointed curve the unit and pullback at the origin split the degree-zero part of its derived direct image. The Gysin map of the origin and trace split the degree-two part. The trace of the unit vanishes by degree. The cross term at the origin is the first Chern class of a line over a field, hence zero. The complement has a single cohomology sheaf in degree one, free over \(\Lambda_n\). These projectors commute with changing coefficients. By K\"unneth and the Weil pairings, geometric degree two of the product with twist two consists of two axes \(\Lambda_n(1)\) and the mixed lattice in the statement modulo \(\ell^n\).

Apply \eqref{lim} in total degree three on the right. Arithmetic degrees zero and three have finite groups by finiteness of invariants and the real-place theorem \cite[I.4.10(c)]{ADT}. Arithmetic degree two with coefficients \(W/\ell^n\) for a lattice of rank \(b\) has stabilizing images. Indeed, the cokernel for transition from \(n+m\) to \(n\) embeds in \(H^3(k,W/\ell^m)\), of order at most \(2^{b r_1(k)}\), where \(r_1\) counts real places. Each real term is a subquotient killed by two. Descending images of bounded finite index stabilize. Thus only arithmetic degree one remains. Kummer theory gives surjective transitions on the axes. The derived limit for the mixed term, followed by taking torsion, is precisely the right side.
All the splittings used on the finite groups are compatible with base extension and trace, by pullback of the origins and the projection formula. Thus the identification respects both field maps.
\end{proof}

\subsection{Separation in the other degrees}

We need a vanishing statement also for curves without rational points. We include the argument since at two a differential to a real-place term can intervene.

\begin{lem}\label{high}
If \(X\) is smooth projective of dimension \(d\) over a number field \(k\), then \(B_\ell^r(X/k)=0\) for \(r=0,1\) and \(r>d\). In each of these ranges the full kernel before taking torsion vanishes.
\end{lem}

\begin{proof}
We use the Mittag--Leffler property, namely eventual stabilization of transition images at each level. It passes to quotient systems, and also to kernels of maps into systems of uniformly bounded finite groups. Indeed let \(f_j:A_j\to C_j\) be the maps with \(|C_j|\le b\). At a fixed level \(i\), let \(P\) be the stabilized image of the \(A_j\). For large \(j\) the quotient of \(P\) by the image of \(\ker f_j\) is a quotient of \(A_j/\ker f_j\), hence has order at most \(b\). These descending kernel images stabilize since a strict decrease increases the index. A uniform bound on the exponents alone would be insufficient. It also passes to extensions: fix a level \(m\), choose \(a\ge m\) stabilizing the subobject images at \(m\), then \(b\ge a\) stabilizing the quotient images at \(a\). For a class at \(b\), lift its quotient at \(a\) from any later level and lift again to that level of the extension. The discrepancy at \(a\) is a subobject class, whose image at \(m\) can also be lifted from the later level. This proves stabilization.

Pass to components over their respective constant fields, so \(X\) is geometrically connected. Degree zero is immediate. For \(r=1\), the unit power classes have surjective transitions, while \(\operatorname{Pic}(X)[\ell^m]\) is finite since Hilbert 90 injects the Picard group into the geometric Picard invariants and geometric Kummer theory gives finite \(\ell^m\)-torsion. Kummer theory gives stabilization in total degree one.

Suppose \(r>d\). Consider the finite-level Hochschild--Serre spectral sequences in total degree \(2r-1\), with terms
\[
 E_2^{u,v}(m)=H^u(k,M_{v,m}),\qquad
 M_{v,m}=H^v(X_{\bar k},\Z/\ell^m(r)).
\]
The number of generators of each geometric coefficient group is bounded independently of \(m\), by comparison over \(\C\) with a fixed finite cellular complex. This bound passes to subquotients including kernels of coefficient transitions. As in Lemma~\ref{mixed}, every term of arithmetic degree at least three has order bounded independently of \(m\), including at two. Arithmetic degree zero does not occur. Degrees one and two occur only if \(r=d+1\).

At \(u=1\) the top geometric trace leaves coefficients \(\mu_{\ell^m}\), so the transitions are surjective. At \(u=2\) the geometric degree is \(2d-1\), if nonnegative. Coefficient transitions are surjective by torsion freeness of top geometric integral cohomology. For any such transition the index of the image in Galois degree two is bounded by the order of degree three with coefficients in its kernel. This is uniformly bounded as above. Hence these images stabilize as well.

For each of these two positions all outgoing differentials have targets in arithmetic degree at least three. These targets remain subquotients of uniformly bounded groups. Passing to kernels and then to quotients thus preserves stabilization on every page. The geometric dimension bounds the number of pages and the final filtration is finite. The extension argument and the derived limit sequence prove the lemma.
\end{proof}

\begin{rem}
In the curve case this argument takes the kernel of the potentially nonzero \(d_2^{2,1}\). It never assumes degeneration in the presence of real places. For explicit obstructions and a description of the differential see \cite[Example 5.3(ii), Proposition 6.1]{PS}.
\end{rem}

\section{Ring class fields and auxiliary characters}\label{fields}

Let \(K=\Q(\delta)\), \(\delta^2=-7\), in a fixed algebraic closure in \(\C\), and write \(c\) for complex conjugation. Its ring of integers is \(\Ocal=\Z[(1+\delta)/2]\). The Minkowski bound \(2\sqrt7/\pi<2\) gives class number one, and the units are the two signs. The curve in \eqref{curve} has discriminant \(-343\), \(j=-3375\) and complex multiplication by \(\Ocal\) \cite{LMfixed}. Its endomorphisms are defined over \(K\), since the action on the tangent line is faithful and the differentials belong to \(K\).

For a rational prime \(v\) write \(O_v=\Ocal\otimes\Z_v\), \(R_v=K\otimes\Q_v\), with conjugation denoted by a bar. We use arithmetic Frobenius for ray characters. By class field theory \cite{CFT}, the finite unit id\`eles map onto \(G_K^{\rm ab}\) with kernel the diagonal signs. Indeed the connected archimedean factor contributes nothing and the class group is trivial.

\subsection{The conductor parameter}
For each \(p\in P\) put \(h_p=t_p-\mathbf 1_{p=7}\) and \(f=\prod_{p\in P}p^{h_p}\). Here \(\mathbf 1_{p=7}\) is one at seven and zero otherwise. The ring class field \(H_f\) of the order \(\Z+f\Ocal\) has
\begin{equation}\label{ring}
 \Gal(H_f/K)\simeq\prod_{p\in P}O_p^\times/U_p(h_p),\qquad
 U_p(n)=
 \begin{cases}
  \Z_p^\times(1+p^n O_p)& n\ge1,\\
  O_p^\times&n=0 .
 \end{cases}
\end{equation}
These denominators are exactly the local units of the order. They absorb the signs independently. Conjugation acts by inversion since the product with a conjugate is scalar.

At a split prime the ratio of the two components modulo \(p^{t_p}\) identifies the quotient with \((\Z/p^{t_p})^\times\). At an inert prime division of the unit counts gives \(p^{t_p-1}(p+1)\). At seven the units modulo \(7^n\), \(n\ge1\), have order \(6\cdot7^{2n-1}\), to be divided by \(6\cdot7^{n-1}\). Thus each factor has order \(p^{t_p-1}c_p\), including the trivial factors for \(2,7\) at \(t_p=1\). The reason for reducing the conductor at seven will appear in \eqref{negative}.

\subsection{The auxiliary parameter}
Write \(T_p=\bigoplus_{i=1}^{n_p}\Z/p^{a_{p,i}}\) with all exponents positive and maximum \(s_p\). Set \(a_{p,0}=s_p\). The extra index will supply one relation. For each pair \((p,i)\), \(0\le i\le n_p\), choose a distinct rational prime \(q=q_{p,i}\) outside \(P\cup\{2,7\}\), split in \(K\), such that \(p^{s_p}\mid q-1\). Impose the following additional conditions.
\begin{itemize}
\item If \(p\) splits in \(K\), choose a generator \(\pi_p\) of one prime over \(p\). Require \(\pi_p/\bar\pi_p\) to be a \(p^{s_p}\)-th power modulo one prime over \(q\). The other choice of prime gives the reciprocal condition.
\item If \(p=2\), also require \(2^{s_p+1}\mid q-1\) and an odd factor greater than one in \(q-1\).
\end{itemize}
Complete splitting in the normal closure of a field obtained by adjoining the relevant roots of unity and radicals suffices. In the last condition one can require divisibility by three. Chebotarev thus supplies infinitely many choices. In every case \(q-1\) has a factor greater than one prime to the assigned \(p\).

Choose the order of the primes above \(q\). From the ratio of the two residue units in \(\F_q^\times\) choose an additive character
\[
 \theta_{p,i}:G_K\longrightarrow\Q_p/\Z_p,\qquad
 \operatorname{ord}(\theta_{p,i})=p^{a_{p,i}},
\]
zero on the other unit factors. The character kills the diagonal signs, is negated under \(c\) on its arguments, and has full order on either inertia at its pair.

\begin{lem}\label{away}
The character \(\theta_{p,i}\) is zero on decomposition groups over \(p\) and over every rational prime inert or ramified in \(K\).
\end{lem}
\begin{proof}
All these places are unramified for the character. For a principal prime the Frobenius evaluation uses the component ratio of a generator or its inverse, by dividing a uniformizer id\`ele by that generator. At split \(p\) this is the prescribed power. At inert primes use a rational generator. At seven the generator \(\delta\) has ratio \(-1\). Every odd-order character kills it, as does the dyadic character because \(2^{a_{2,i}+1}\mid q_{2,i}-1\).
\end{proof}

Let \(F_{p,j_p}/K\) be defined by the kernel of
\begin{equation}\label{theta}
 \Theta_{p,j_p}=\sum_{i=0}^{n_p}\alpha_{p,i,j_p},\qquad
 \alpha_{p,i,j}=p^{s_p-j}\theta_{p,i}.
\end{equation}
Inertia at index zero has order \(p^{j_p}\) and supplies the entire cyclic quotient. It acts trivially on \(H_f\) and on every other factor. For
\begin{equation}\label{compositum}
 L=H_f\prod_{p\in P}F_{p,j_p},\qquad k=k_{\jj,\ttt}=L^{\langle c\rangle}
\end{equation}
the group over \(K\) is consequently a direct product of the indicated factors. Each defining kernel is stable under conjugation, which acts by inversion on the whole group over \(K\). Thus \(L/\Q\) is Galois with generalized dihedral group, \(k\subset\mathbf R\), and \(L=kK\). In particular \([k:\Q]=[L:K]\) has the value in Theorem~\ref{grid}. The fields increase for coordinatewise increases with the choices held fixed. At \(j_p=t_p=s_p\), vary one index-zero prime, using a fresh eligible prime each time. It ramifies in \(L\) by the specified inertia and is unramified in \(K\). Since \(L=kK\), base change shows \(L/k\) is unramified there. Thus the prime ramifies in \(k\) and distinguishes that field from the other choices. When \(P\) is empty take \(L=K\) and \(k=\Q\).

\section{The integral endomorphism module}\label{endo}
Fix the coefficient prime \(\ell\). Abbreviate \(O=O_\ell\) and \(R=R_\ell\). Lemma~\ref{mixed} leaves
\begin{equation}\label{lat}
 V=T_\ell E\otimes T_\ell E\simeq\EndO(T_\ell E)(1),\qquad
 A=\EndO(T_\ell E)\otimes(\BbbD).
\end{equation}
Here \(T_\ell E\) denotes the Tate module of the curve, whereas \(T_\ell\) without the curve denotes the primary subgroup of the target. The Weil pairing and the trace pairing on the full matrix lattice are perfect even at two.

\subsection{The image at a coefficient place}
By complex uniformization \(T_\ell E\) is free of rank one over \(O\). In such a basis \(G_K\) acts through units \(u\) of \(O\), and \(c\) acts by \(x\mapsto a\bar x\) with \(a\in O^\times\). Put \(\chi=u/\bar u\). We keep the same basis at every field in the family.

For a finite unit id\`ele \(w\), the CM action ratio is \(w_\ell/\bar w_\ell\) or its inverse with a consistent choice of conventions. Indeed at a good prime of \(K\) away from \(\ell\), Frobenius on the Tate module acts by a generator of the prime ideal in the chosen CM type, by \cite[Proposition~4.1 and its proof, Corollary~4.2]{RS}. The generator is unique up to sign. Dividing a prime id\`ele by this generator gives the reciprocal component at \(\ell\). Comparing at such primes and using density proves the assertion. In particular \(\chi\) is unramified outside \(\ell\), even at bad places away from \(\ell\).

For \(\ell\in P\) the image \(\chi(G_L)\) consists of the ratios from \(U_\ell(h_\ell)\). The containment follows from \eqref{ring}. The reverse containment already holds on inertia at one place over \(\ell\). Indeed the auxiliary extensions are unramified at \(\ell\), and the other ring factors have trivial inertia there. At a split prime one unit coordinate suffices to realize all ratios, of the form \((v,v^{-1})\). This argument also applies with the full unit group for \(\ell=2,7\) absent from \(P\), as these primes were excluded from the auxiliary lists.

The ratio determines conjugation on the rational endomorphism algebra, hence also on the integral lattice and every quotient. Thus in the cases just described one decomposition group realizes the entire image on each \(A[\ell^n]\). Proposition~\ref{dual} applies over the totally imaginary field \(L\) with its finite-level hypothesis satisfied, even in the absence of cyclicity.

\subsection{The ramified lattice}
An endomorphism over \(\Q_\ell\) has a unique expression \(x\mapsto bx+d\bar x\), with \(b,d\in R\). This holds also for the split algebra. Testing on \(1,(1+\delta)/2\) gives
\[
 \EndO(O)=\{(b,d)\in R^2:b+d\in O,\ \delta d\in O\}.
\]
One must retain the second condition at seven. In the quotient \(A=R^2/\EndO(O)\) the map given by \(b\bmod\delta^{-1}O\) fits into
\begin{equation}\label{lattice}
 0\longrightarrow R/O\xrightarrow{\,d\mapsto(0,d)\,}A
       \longrightarrow R/\delta^{-1}O\longrightarrow0 .
\end{equation}
Indeed the projection of the lattice onto the first factor is \(\delta^{-1}O\), whereas its pure second-coordinate lattice is \(O\).

Over \(G_L\) the quotient has trivial action and the kernel has action by \(\chi\). A strictly locally trivial cocycle projects to a homomorphism vanishing on all decomposition groups, hence to zero by Chebotarev. A coboundary of \((b,d)\) is the coboundary of \((0,d)\), locally as well as globally. Consequently
\[
 \supp_L(A)\simeq \supp_L\big((R/O)(\chi)\big).
\]
This argument uses divisible coefficients. The order of the pure primitive may increase. For finite-level duality we used the full lattice in \eqref{lat}.

\section{Local triviality and the global character count}\label{count}

\subsection{Testing squares}
Let \(z:G_L\to R/O\) be a cocycle for the multiplier \(\chi\) that is a coboundary at every place of \(L\).

\begin{lem}\label{reflection}
For \(g\in G_\Q\setminus G_K\) one has \(g^2\in G_L\) and
\[
 z(g^2)=0.
\]
For \(h,h'\in G_L\) one has
\begin{align}
 z(ghg^{-1})&=-\chi(h)^{-1}z(h),\label{reflect}\\
 (\chi(h')-1)z(h)&=(\chi(h)-1)z(h').\label{commute}
\end{align}
\end{lem}
\begin{proof}
Every element outside the subgroup over \(K\) in \(\Gal(L/\Q)\) squares to one. On the Tate module \(g\) is semilinear, so \(g^2\) acts by a scalar. In particular \(\chi(g^2)=1\).

Choose a finite normal quotient over \(\Q\) detecting \(L\) and the values of \(z\) on \(G_L\). For instance take the normal core of its open zero subgroup. For \(x\in G_L\) and \(n\) in the core one has \(z(xn)=z(x)\) by the cocycle rule. Normality gives \(z(nx)=z(x)\) as well. By Chebotarev choose a rational prime unramified in this quotient and a prolongation with Frobenius lift \(\sigma\) having the prescribed image of \(g\). Its image on \(L\) has order two. The square \(\sigma^2\) lies in a decomposition group over \(L\), and acts trivially on \emph{all} of \(R/O\) by semilinearity of \(\sigma\). Thus local triviality gives \(z(g^2)=z(\sigma^2)=0\). Trivial action on just the finite values of \(z\) would not suffice to kill a local coboundary with a larger primitive.

Now \((gh)^2=(ghg^{-1})g^2h\) and \(\chi(ghg^{-1})=\chi(h)^{-1}\). Expanding the cocycle gives \eqref{reflect}. Applying it to \(hh'\) and comparing with the cocycle identity on the two conjugates gives \eqref{commute}.
\end{proof}

If \(\ell\notin P\cup\{2,7\}\), there exists \(h'\in G_L\) with \(\chi(h')-1\) a unit of \(O\). Indeed, before passing to \(L\) the residue ratio on inertia has order \(\ell-\epsilon_\ell\), by the split description or the finite-field norm. If \(\ell\) is an auxiliary prime \(q_{p,i}\), passage to \(L\) costs at most a \(p\)-power index. The prime is split, and the extra factor of \(q_{p,i}-1\) prime to \(p\) survives. A nontrivial residue ratio at a split prime differs from one in both components. Otherwise inertia is unchanged. Equation~\eqref{commute} now exhibits \(z\) as the coboundary of \((\chi(h')-1)^{-1}z(h')\). This proves zero strict group at these primes, without any hypothesis on finite-level strict groups.

\subsection{Normalization at the coefficient prime}
For the remaining primes put \(t=t_\ell\) if \(\ell\in P\), and \(t=1\) at an absent \(2\) or \(7\). At each of these two primes \(t=1\) indeed corresponds to the full unit group. Subtract a global coboundary using a local primitive to make \(z\) vanish on one decomposition group at \(\ell\). This representative is unique, since a coboundary zero on that group is zero globally by the full local image.

The ideal generated by all the \(\chi(h')-1\) is \(\ell^tO\) if \(\ell\ne7\) and \(\delta^{2t-1}O\) if \(\ell=7\). In the split case the ratios are \((v,v^{-1})\) with \(v\in1+\ell^t\Z_\ell\), and \(v=1+\ell^t\) works in both components. At an inert prime use the ratio from \(1+\ell^t\delta\). At seven the permitted units have the form \(w=x+y\delta\) with \(x\) a unit in \(\Z_7\) and \(y\in7^{t-1}\Z_7\). The difference \((w-\bar w)/\bar w\) attains its least valuation for \(w=1+7^{t-1}\delta\).

Using \(h'\) in the chosen decomposition group in \eqref{commute} now puts the values of \(z\) in
\begin{equation}\label{values}
 U_{\ell,t}^{\rm val}=
 \begin{cases}
  \ell^{-t}O/O&\ell\ne7,\\
  \delta^{-(2t-1)}O/O&\ell=7 .
 \end{cases}
\end{equation}
This group is fixed pointwise by \(G_L\), so \(z\) is additive. By \eqref{reflect} conjugation on arguments by every element outside \(G_K\) negates \(z\). Products of two such elements comprise \(G_K\), which therefore preserves \(z\) on arguments. In particular \(z\) vanishes on every conjugate decomposition group at \(\ell\). Elsewhere the action is unramified and a local coboundary vanishes on inertia. Hence \(z\) is unramified everywhere.

\subsection{Extending and subtracting characters}
The kernel of this normalized character is open and normal over \(\Q\). In the quotient by the kernel every element over the nonidentity of \(\Gal(K/\Q)\) squares to one by Lemma~\ref{reflection}. It follows that \(c\) inverts the entire subgroup over \(K\), forcing that subgroup to be abelian. Extend \(z\) additively to this finite abelian group with values in the divisible group \(R/O\). Such an extension exists by injectivity of divisible groups, or by adjoining generators and solving each multiplication equation in \(R/O\). Its inflation \(\widetilde z\) to \(G_K\) is negated on conjugate arguments. The extension need not preserve the order of the character. This point allows the argument at two.

\begin{prop}[The full strict group]\label{allchars}
When \(\ell\notin P\), \(\supp_L(A)=0\). For \(p=\ell\in P\), abbreviate \(j=j_p\), \(t=t_p\), \(b_i=\max(0,a_{p,i}+j-s_p)\). There is an isomorphism
\begin{equation}\label{homgroup}
 \bigoplus_{i=1}^{n_p}\Hom\big(\im\alpha_{p,i,j},U_{p,t}^{\rm val}\big)
 \ \xrightarrow{\ \sim\ }\ \supp_L(A)
\end{equation}
sending a tuple of homomorphisms to the restriction of their sum composed term by term with the auxiliary characters. The domain of the \(i\)-th homomorphism has order \(p^{b_i}\).
\end{prop}

\begin{proof}
We have disposed of \(\ell\notin P\cup\{2,7\}\). In the remaining cases restrict \(\widetilde z\) to inertia at a prime of \(K\). Since \(z\) is unramified, this restriction factors through the image of inertia in \(\Gal(L/K)\).

At each prime over \(r\in P\), inertia maps onto precisely the \(r\)-factor of \eqref{ring}. If \(r\) splits, either place suffices and the values at the other follow by negation on conjugate arguments. Thus one character of the product \eqref{ring} matches all these inertia restrictions. Subtract it. This changes nothing on \(G_L\) and removes even the \(\ell\)-primary contribution of \(r-\epsilon_r\) for \(r\ne\ell\). Counting one prime in isolation without this step could retain spurious characters.

At an auxiliary pair \(q_{r,i}\) the inertia image is cyclic of order \(r^{\max(0,a_{r,i}+j_r-s_r)}\). For \(r\ne\ell\) it contributes nothing to a character with values in \(R/O\). For \(r=p=\ell\) this quotient is realized by \(\alpha_{p,i,j}\) on either inertia. Match the value at one by a homomorphism from its image into \(R/O\). Negation on conjugate arguments again gives the match at the other. Subtract all these matched characters, including index zero. The remaining character is unramified everywhere over \(K\) and hence zero by class number one. This already proves the claim at absent primes.

On \(G_L\) the relation \(\sum_i\alpha_{p,i,j}=0\) eliminates index zero, since \(\im\alpha_{p,0,j}=(\Q_p/\Z_p)[p^j]\) contains every other image. There are no further relations. Indeed take an inertia element at \(q_{p,i}\) for \(i>0\) giving any prescribed value in its image, then multiply by an inertia element at \(q_{p,0}\) giving the negative value. The product belongs to \(G_L\) and has every other positive-index value zero. This test also shows that each surviving homomorphism already takes values in \eqref{values}. The bound applies separately to each coordinate, even if its original extension needed larger denominators. This proves the upper bound and independence, including layers where some \(b_i=0\).

Conversely each surviving summand gives an additive character on \(G_L\) with fixed values and hence a cocycle. It is unramified there. At its own pair the other terms of \(\Theta_{p,j}\) are unramified, so the restriction of the corresponding inertia to \(G_L\) kills \(\alpha_{p,i,j}\). At other places unramifiedness is immediate. It vanishes above \(p\) and at the nonsplit primes by Lemma~\ref{away}.

At a remaining place over a split rational prime different from \(p\), the multiplier on Frobenius is a positive integral power of the ratio of a prime generator and its conjugate or of the reciprocal. This holds even if the place ramifies in \(L/K\), since the multiplier is unramified over \(K\) there. The ratio has infinite order by the distinct ideals in numerator and denominator. Its power minus one is invertible in \(R\), in both components when split, so acts surjectively on \(R/O\). Solving the coboundary equation on Frobenius suffices on the unramified quotient by continuity. The primitive need not lie in \eqref{values}. This proves strictness. The obtained representatives are normalized, and uniqueness of normalization proves \eqref{homgroup}.
\end{proof}

\section{Descent to the real subfield and field maps}\label{maps-section}

\subsection{Two descent arguments}
For odd \(\ell\), restriction and half the trace identify \(I_k(V)\) with \(I_L(V)^{\langle c\rangle}\), since these maps preserve torsion and all power intersections. Proposition~\ref{dual} and the preceding calculation give a perfect pairing with the \(c\)-fixed part of \(\supp_L(A)\). Indeed the finite-level condition holds at selected primes, while at a prime with zero strict group the injection already suffices. The projector \((1+c)/2\) on both sides preserves perfect duality.

On the pure antilinear map \(d\) in \eqref{lattice}, conjugation by \(x\mapsto a\bar x\) gives \((a/\bar a)\bar d\). Normalized representatives are stable under \(c\), since they vanish at all coefficient places. The argument of each character in \eqref{homgroup} contributes a minus sign. Thus scaling the values by \(a^{-1}\) leaves the negative eigengroup for the bar action on \eqref{values}. For odd \(p\), \(O=\Z_p+\delta\Z_p\). At seven one has
\[
 \delta^{-(2t-1)}O=7^{-(t-1)}\Z_7+7^{-t}\delta\Z_7 .
\]
In particular the positive coordinate at seven has order \(7^{t-1}\). At every selected odd prime the surviving values identify by the fixed map
\begin{equation}\label{negative}
 p^{-t}\Z_p/\Z_p \ \xrightarrow{\ \sim\ }\ a(U_{p,t}^{\rm val})^-,
 \qquad u\longmapsto a\delta u .
\end{equation}
This explains the full order \(7^t\) from conductor exponent \(t-1\).

At two the integral splitting \(O_2=\Z_2\times\Z_2\) replaces averaging. Over \(L\) the conjugation action on the two diagonal matrix lines of \eqref{lat} is trivial before twisting, and on the two off-diagonal lines it has the two reciprocal ratio characters. Complex conjugation exchanges the lines in each pair. Choosing one off-diagonal character \(\psi\) once and for all gives, integrally over \(k\),
\begin{equation}\label{split}
 V\simeq \Ind_{G_L}^{G_k}\Z_2(1)\ \oplus\
 \Ind_{G_L}^{G_k}\big(\Z_2(\psi)(1)\big).
\end{equation}
Indeed the two coset copies are sent to the chosen line and its translate by \(c\). The trace pairing matches opposite off-diagonal positions. The corresponding discrete dual lines are trivial and of character \(\psi^{-1}\), respectively.

Shapiro at every finite level and \eqref{lim} give exactly one term from each pair. The trivial dual line has zero strict group by Chebotarev. The other gives one component of \eqref{homgroup}, with values \(2^{-t}\Z_2/\Z_2\), because the split summands have independent local conditions. In taking this component we retain the square test of Lemma~\ref{reflection}. A locally trivial cocycle on the chosen dual line extends by zero in the other component over \(L\), so \(z(g^2)=0\) for every \(g\in G_\Q\setminus G_K\). The extension of normalized characters preceding Proposition~\ref{allchars} uses this vanishing before projection. Negation under conjugation alone gives only \(2z(g^2)=0\). Proposition~\ref{dual} applies also to this individual line, by the full decomposition image. At an absent two both strict groups vanish. No division by two occurs.

\subsection{Identifying the groups}

For each \(p\in P\) identify \(T_p^\vee\) with a direct sum of cyclic character groups by sending chosen dual generators to the characters \(\theta_{p,i}\), \(i>0\). These choices stay fixed. Every homomorphism from \((\Q_p/\Z_p)[p^{b_i}]\) to \(p^{-t}\Z_p/\Z_p\) is scalar multiplication with image killed by \(p^t\). With \eqref{negative} or the same dyadic projection throughout, the discrete group paired with \(B_p^2(X_k/k)\) is therefore
\begin{equation}\label{discrete}
 W_p(j,t)=
 \left(\bigoplus_{i>0}\langle\alpha_{p,i,j}\rangle\right)[p^t]
 \simeq (p^{s_p-j}T_p^\vee)[p^t].
\end{equation}
The symbols in the sum denote the original characters on \(G_K\), whose restrictions we use, so the spaces at comparable indices sit in a common group.

The pairing with \eqref{target} is
\begin{equation}\label{pairing}
 \left\langle [p^{s_p-j}y],\lambda\right\rangle=\lambda(y)
 \quad(y\in T_p,\ \lambda\in W_p(j,t)).
\end{equation}
The factor \(p^{s_p-j}\) on the character side kills the ambiguity in the choice of \(y\), and the bound \(p^t\lambda=0\) gives descent modulo the subgroup in \eqref{target}. On a summand of order \(p^{a_{p,i}}\) the two groups have order \(p^{\min(t,b_i)}\) and their generators can be paired to \(1/p^{\min(t,b_i)}\) modulo \(\Z_p\). The pairing is thus perfect. This proves the group calculation in Theorem~\ref{grid}. For \(P=\varnothing\) the preceding absence argument applies at every prime. Lemma~\ref{high} gives the other cycle degrees. Together with the degree and infinitude in Section~\ref{fields}, this proves Theorem~\ref{fixed}.

\subsection{Restriction and trace}

Use the indices and constants of Theorem~\ref{grid}. Write \(j=j_p\), \(t=t_p\), \(e=e_p\), \(d=d_p\). For the two totally imaginary fields \(L=kK\), \(L'=k'K\) we have \(L'=Lk'\) and \(L\cap k'=k\), since \(k'\subset\mathbf R\) and \(L/k\) is obtained by adjoining \(\sqrt{-7}\). Thus restriction commutes with passage to \(L,L'\), and the one-coset base change formula gives
\[
 \Res_{L/k}\Tr_{k'/k}=\Tr_{L'/L}\Res_{L'/k'} .
\]
At odd primes these identities work directly on the fixed parts. At two use Shapiro as restriction to \(L\) followed by the chosen projection in \eqref{split}. This projection is \(G_L\)-linear and commutes with the right-hand trace. In particular there is no extra index-two multiplier. Proposition~\ref{dual} reduces our task to computing the maps on \eqref{discrete} in the opposite directions.

Discrete restriction is inclusion \(W_p(j,t)\subset W_p(j+e,t+d)\). The same characters restrict and remain normalized. To compute discrete corestriction choose representatives \(r\in G_L\) for \(G_L/G_{L'}\) from products of inertia at conductor places and index-zero places. This is possible since the increments in each factor of \eqref{compositum} are precisely the corresponding inertia increments. In a split pair use one of the places.

An upstairs normalized representative \(\beta\) in the surviving value coordinate extends additively to \(G_K\) by its positive-index characters and kills the chosen representatives. Only additivity of this extension is used. For \(h\in G_L\) write \(hr=r'h_r\), \(h_r\in G_{L'}\). Then \(\beta(h_r)=\beta(h)\) using the extension on the right. The transfer cocycle is
\[
 h\longmapsto\sum_r r'\,\beta(h_r)
       =\left(\sum_r\chi(r)\right)\beta(h),
\]
where one projects to the selected multiplier at two. Indeed \(r\mapsto r'\) permutes the representatives. This cocycle is already normalized because the extension vanishes on the coefficient decomposition groups. All increments except the \(p\)-conductor act trivially on the values, with multiplicity \(p^eD_p\).

\begin{lem}[Conductor sum]\label{sum}
The sum of the multipliers for the remaining conductor increment acts by \(N_p\) of \eqref{nfactor} on the values upstairs.
\end{lem}
\begin{proof}
At two these multipliers, in the selected component, run through \(1+2^t b\) modulo \(2^{t+d}\), \(0\le b<C\). Inversion permutes the residues. Their sum is \(C+2^t C(C-1)/2\).

For odd \(p\), normalize the valuation \(v\) by \(v(p)=1\) in the unramified case, componentwise in the split case, and \(v(\delta)=1\) at seven. Set
\[
 h_0=v(p),\qquad b_0=
 \begin{cases}t&p\ne7,\\2t-1&p=7.\end{cases}
\]
Choose a ratio \(y\) from conductor inertia with \(v(y-1)=b_0\) as in the normalization argument. Since \((p-1)b_0>h_0\), the binomial expansion gives
\(v(y^{p^i}-1)=b_0+i h_0\)
by induction, the linear term having strictly least valuation at each step. A further power prime to \(p\) leaves the valuation unchanged. The higher conductor subgroup acts trivially on \eqref{values} at \(t+d\), and the powers \(1,y,\ldots,y^{C-1}\) act by pairwise distinct multipliers on that value group. They therefore represent all cosets, whose number is \(C\).

For the sum use
\[
 \sum_{i=0}^{C-1}y^i-C
      =\sum_{u=2}^{C}\binom Cu(y-1)^{u-1}.
\]
Each term has valuation at least
\[
 h_0(d-v_p(u))+(u-1)b_0\ \ge\ h_0d+b_0 .
\]
The first bound follows from \(u\binom Cu=C\binom{C-1}{u-1}\). For the second use \((u-2)b_0\ge h_0v_p(u)\). When \(v_p(u)=b\ge1\) this follows from \(p^b-2\ge b\) for odd \(p\), and from \(7^b-2\ge2b\) at seven. Thus the difference annihilates \eqref{values} at the upper level, in both components if split. This proves the lemma.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{grid}]
Discrete corestriction is \(p^e D_p N_p\) in the ambient character group. It lands in \(W_p(j,t)\) since \(p^d\mid N_p\). For \(x=p^{s_p-j}y\) and \(x'=p^{s_p-j-e}y'\), formula~\eqref{pairing} gives
\begin{align*}
 \langle [p^e x'],\lambda\rangle
    &=\lambda(y')=\langle [x'],\Res\lambda\rangle,\\
 \langle [D_pN_p x],\lambda'\rangle
    &=\lambda'(p^eD_pN_p y)
      =\langle [x],\operatorname{cor}\lambda'\rangle .
\end{align*}
The displayed representatives are well defined in the respective quotients, using \(p^d\mid N_p\) for restriction. Perfectness and adjunction give \eqref{maps}.
\end{proof}

The lower composite is multiplication by \([k':k]\), as \(N_p\equiv C\bmod p^t\). At two with \(d>0\) the sharper congruence is
\[
 N_2\equiv 2^d+2^{t+d-1}\pmod{2^{t+d}} .
\]
For \(t=1\) and \(d>0\) the expression for \(N_2\) gives \(C^2\), divisible by \(2^{1+d}\) since \(2d\ge1+d\). Thus restriction on the full 2-part is zero. For \(d=0\) the sum of representatives gives \(N_2=1\). If \(e_2=d_2=0\), varying only odd coordinates acts there by an odd multiplier.

\subsection{Two examples}

\begin{ex}[A real quadratic field]\label{twoex}
For \(T=\Z/2\) take \(q_{2,0}=113\), \(q_{2,1}=137\). Both split, being \(1,4\bmod7\), and both are \(1\bmod8\) with \(112=16\cdot7\) and \(136=8\cdot17\). The generator \((1+\delta)/2\) has norm two. Its component ratio is a square at either auxiliary pair because the ratio and product have the same square class and two is a square at both primes. Thus the two quadratic ratio characters are the restrictions by norm of the quadratic Dirichlet characters. At \(j=t=1\) the ring factor is trivial and the real field is
\[
 k=\Q(\sqrt{113\cdot137})=\Q(\sqrt{15481}).
\]
The group \(B_2^2\) is cyclic of order two. Every other coefficient prime gives zero.
\end{ex}

\begin{ex}[Three coefficient primes]\label{mixedex}
For \(T=\Z/42\) retain the same dyadic pair and add
\[
 (q_{3,0},q_{3,1})=(37,67),\qquad
 (q_{7,0},q_{7,1})=(29,43).
\]
Their residues modulo seven are \(2,4,1,1\), so all split. The first pair is \(1\bmod3\) and the second \(1\bmod7\). Three is inert and seven is ramified. No split-generator condition is needed for either new pair. At \(j_p=t_p=1\) for all three primes, the conductor is \(6\). The ring factor has order four, entirely from three. The degree is \(2\cdot12\cdot7=168\), and the primary groups have orders \(2,3,7\). This illustrates why the ring character at three must be removed even in the dyadic calculation. Increasing only \(t_3\) by one multiplies the order-two group by three, hence acts as the identity on it.
\end{ex}

\section{Realization on a rational fourfold}\label{geometry}

Let \(V\) be smooth projective over a number field and \(Z\) a smooth closed center of pure codimension \(c\ge2\). For \(W=\operatorname{Bl}_Z V\) we have
\begin{equation}\label{blow}
 B_\ell^r(W)=B_\ell^r(V)\oplus
                  \bigoplus_{a=1}^{c-1} B_\ell^{r-a}(Z),
\end{equation}
where the base is understood. To see compatibility with finite levels put \(\Lambda=\Z/\ell^m\). Write \(\pi:W\to V\), \(i:Z\to V\), \(j:D\to W\), \(q:D\to Z\) for the blow-up, inclusion, exceptional divisor and its projection. Set \(\xi=c_1(\Ocal_D(1))\). The map
\[
 \Lambda_V\oplus\bigoplus_{a=1}^{c-1}i_*\Lambda_Z(-a)[-2a]
                  \longrightarrow R\pi_*\Lambda_W
\]
given by pullback and \(j_*(\xi^{a-1}q^*(-))\) is an isomorphism. Indeed off \(Z\) this is immediate, and on geometric stalks over \(Z\) proper base change gives the cohomology of \(\mathbf P^{c-1}\). The additional maps give \(-\xi^a\) since restriction after divisor Gysin is multiplication by the Chern class of the normal bundle \(\Ocal_D(-1)\). Together with the unit these give the projective space basis. These are compatible constructions with the Kummer classes and Gysin maps, as in \cite[\S\S16, 23]{LEC}. Twist by \(r\), take cohomology in degree \(2r-1\) at each level and apply \eqref{lim}. The first derived limit and torsion commute with finite direct sums, proving \eqref{blow}. The same projective space basis gives the analogous rule for projective space over a field.

If a surface over a number field is viewed as a scheme over \(\Q\) by composing structure maps, its absolute \'etale site and twists are unchanged. Its term in \eqref{blow} is its arithmetic cohomology over its original field. There is no factor of the field degree.

\begin{prop}\label{embed}
Let \(S\) be a finite disjoint union of smooth projective surfaces over number fields, considered over \(\Q\). There exists a smooth projective rational fourfold \(Y/\Q\) such that \(B_\ell^r(Y/\Q)\simeq B_\ell^{r-1}(S/\Q)\) for all \(r,\ell\).
\end{prop}
\begin{proof}
We spell out the projection argument for possibly conjugate components. For classical double points of a projected surface compare \cite[\S2]{CF}. 
Choose a sufficiently positive embedding and use five general sections to define \(f:S\to\mathbf P^4\). Work geometrically for the dimension counts. One can prescribe independently the values at any three distinct points, or first jets at any two distinct points. For example take a Veronese of degree at least three of an embedding. For first jets at one point while killing the other, multiply arbitrary linear forms by the square of a form vanishing at the other but nonzero at the first. The assertion for three values follows by products of separating linear forms. A fixed point being a base point imposes five conditions. Failure of injectivity of the differential at a fixed point free of base points has codimension three in the space of \(4\)-by-\(2\) derivative matrices. Both counts exceed the dimension two of the point parameter.

Images agreeing at a fixed pair impose four conditions. Hence for a general tuple there are only finitely many ordered pairs of distinct points with the same image, by the fibre dimension bound on this incidence space. For a fixed triple the condition imposes eight, more than the parameter dimension six. At an identified pair, failure of the two derivative images to span the four-dimensional tangent space imposes at least one additional condition by independence of jets. For the pair incidence also discard the locus with positive-dimensional fibre. This is constructible and its closure is proper by the dimension bound. Together with the other exceptional loci the resulting union of closures is defined over \(\mathbf Q\), since the argument includes all component pairs and their conjugates. Equivalently, use the incidences on the products over \(\mathbf Q\) with diagonals removed, and the rank conditions on the first jets. The complementary dense open of the affine parameter space has rational points since \(\mathbf Q\) is infinite.

Let \(P\) be the reduced finite set of double images, defined over \(\mathbf Q\), and \(P'=f^{-1}P\). The pullback ideal cuts out the reduced set \(P'\), by injectivity of the differential and Nakayama. The induced proper map
\[
             S'=\operatorname{Bl}_{P'} S\ \longrightarrow\
                     V=\operatorname{Bl}_{P}\mathbf P^4
\]
is a closed immersion. Away from the exceptional fibres it is injective on geometric points and has injective differential. Over a double point the two exceptional lines map linearly into the exceptional \(\mathbf P^3\) as the projectivizations of complementary tangent subspaces, hence are disjoint. Normal to each line the differential is nonzero modulo the exceptional divisor's tangent space because the divisor pulls back with multiplicity one, by the ideal equality. This proves the same two conditions everywhere. Apply the proper, unramified, universally injective criterion \cite[Tag 06ND]{Stacks}.

Take \(Y=\operatorname{Bl}_{S'}V\). This is smooth, projective and rational. By Lemma~\ref{high} and \eqref{blow}, points and projective space contribute zero in all cycle degrees. Thus the two point blow-ups do not change the groups, and the final center has codimension two. This proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{four}]
Take \(X_k\) from Theorem~\ref{fixed} and view it over \(\Q\) by composing structure maps. Proposition~\ref{embed} with this one surface gives exactly the required groups. For \(T=0\) one can also take projective space.

For a disconnected smooth center, first separate it into disjoint parts of pure codimension. The blow-ups on these disjoint parts commute and a divisorial part contributes nothing. In dimensions at most three each nontrivial smooth blow-up adds only terms from points and curves. Their groups vanish in all cycle degrees by Lemma~\ref{high}. Weak factorization over the ground field \cite[Theorem 0.3.1, case (1), clauses (3) and (5)]{AKMW}, with projective intermediates, therefore gives birational invariance in those dimensions, and vanishing for \(k\)-rational varieties over the ground field \(k\). The construction itself does not require weak factorization.
\end{proof}

\clearpage
\appendix
\section{An alternative using both signs of a class group}\label{alternative}

This appendix gives a second construction with a different degree and a separate class-group calculation. It uses the common duality and product lemmas, but does not require the fixed-square computation. We use local notation throughout the appendix. In particular \(K\) now denotes a varying totally imaginary field and \(X\) a product with a quadratic twist.

\begin{thm}[One selected odd prime]\label{surface}
Fix an odd prime \(p\). There exist a number field \(H^+\subset\mathbf R\) of degree \(h<p\) and a product \(X=E\times E^{(D_0)}\) over \(H^+\), the second factor a quadratic twist of the first, with the following property. Given \(s\ge1\) and a finite abelian group \(T\) killed by \(p^s\), there are fields \(k_{j,t}\) containing \(H^+\), increasing in each index for \(0\le j\le s\) and \(t\ge1\), such that
\[
 [k_{j,t}:\Q]=h p^j\varphi(p^t),\qquad
 B_\ell^2(X_{k_{j,t}}/k_{j,t})\simeq
 \begin{cases}
  p^{s-j}T/p^t(p^{s-j}T)& \ell=p,\\
  0& \ell\ne p.
 \end{cases}
\]
Infinitely many distinct top fields \(k_{s,s}\) of this degree can be used, giving \(T\) at \(p\). Total reality of \(H^+\) is not required.
\end{thm}

This result specifies the groups up to isomorphism. Formula~\eqref{maps} belongs to the construction in the main text. We make no assertion here about compatible identifications of the maps in the alternative family.

\subsection{A tower with two prescribed signs}\label{genus}

Prescribing an abelian \(p\)-class group over some number field already follows from results on \(p\)-class tower groups, for example \cite{HMR}. Here we use a cyclic extension of specified degree, with both signs over an imaginary quadratic field and control of the intermediate layers. The ramification matrix method is related to Gerth \cite[\S2]{Gerth} and classical genus theory \cite{Gras}. If all nontrivial ramification indices are the full degree, the propagation of minimal first-layer orders also follows from Gras \cite[Theorem~3.1]{Stability}. In that case the base units are signs, hence norms, and the two sets of ramified places below have sizes \(r+1\) and \(2r+1\), where \(r\) is the number of cyclic factors of \(T\). The corresponding orders at layer \(j\) are \(p^{rj}\) and \(p^{2rj}\). We give the calculation directly, including the case of different ramification depths.

Fix the odd prime \(p\). We use an imaginary quadratic field \(M\) with units \(\{\pm1\}\), class number \(h<p\), in which \(2\) is inert and \(p\) splits into principal primes. One choice is
\[
               M=\Q(\sqrt{a^2-4p}),
\]
where \(a=1\) unless this gives \(\Q(\sqrt{-3})\), in which case take \(a=3\). In the latter case \(p\ge7\) and \(9-4p\) is prime to three. The order discriminant is \(5\bmod8\) and prime to \(p\), and \((a+\sqrt{a^2-4p})/2\) has norm \(p\). The fundamental discriminant is also \(5\bmod8\). By Minkowski's bound every class has an integral ideal of norm at most \(x=4\sqrt p/\pi\). Their number is at most
\(\sum_{n\le x}\tau(n)\le x(1+\log x)<p\)
for \(p\ge11\), by checking \(11\) and differentiating the ratio to \(p\). For \(p=3,5,7\) the discriminants are \(-11,-19,-19\) respectively. The sharper bound \(2\sqrt{|\mathrm{disc}(M)|}/\pi<3\) gives class number one by inertness of two.

Let \(c\) denote complex conjugation. Use \(C(F)=\Cl(F)_{(p)}\) for the ordinary ideal class group at \(p\) and superscripts \(\pm\) for the signs of \(c\). Write \(H\) for the Hilbert class field of \(M\). In this section all ray characters use arithmetic Frobenius. For the class field theory conventions and ingredients see \cite{CFT}.

\begin{prop}\label{tower}
Given \(s,T\) as in Theorem~\ref{surface}, there exist infinitely many totally real cyclic extensions \(L_s/\Q\) of degree \(p^s\) in which \(p\) is inert. Their ramified primes can avoid any prescribed finite set. For the subfields \(L_j\) of degree \(p^j\), put \(F_j=L_jM\). Then
\[
 C(F_j)^+\simeq C(F_j)^-\simeq p^{s-j}T .
\]
\end{prop}
\begin{proof}
Put \(d=p^s\), write \(T=\bigoplus_{i=1}^r\Z/e_i\) with \(e_i=p^{a_i}>1\), and set \(f_i=d/e_i=p^{t_i}\). The empty list is allowed. Avoid the prescribed set, \(2p\) and the discriminant of \(M\) throughout. Choose distinct rational primes \(q_i\) split completely in \(H(\mu_{e_i})\), primes \(\mathfrak q_i=(\pi_i)\) over them in \(M\), and surjective additive Dirichlet characters \(\lambda_i\) modulo \(q_i\) with values in \(\Z/e_i\).

Choose another prime \(q_0\) inert in \(M\), congruent to one modulo \(d\), with a character \(\lambda_0\) modulo \(q_0\) onto \(\Z/d\). We can prescribe
\[
            \lambda_0(p),\lambda_0(q_1),\ldots,\lambda_0(q_r)\pmod p
\]
independently. Indeed these rational primes are independent modulo \(p\)-th powers over \(\Q(\mu_d)\). Otherwise a positive rational product with some valuation prime to \(p\) has a real \(p\)-th root there. The extension generated by that real radical has degree \(p\) by the valuation, and is not normal, impossible inside an abelian field. Thus Kummer theory provides arbitrary symbols. The quadratic field is disjoint from \(\Q(\mu_d)\) since \(p\) splits in it, and adjoining it is disjoint from the Kummer extension over the cyclotomic field by degree. Apply Chebotarev in the Galois compositum, choosing the prime above \(q_0\) to give the prescribed element. After identifying \(\mu_p\) additively, the character on residue units given by the \(p\)-th power residue symbol lifts to order \(d\) by cyclicity. Infinitely many choices are available.

Let \(L_s\) be cut out by \(\chi=\lambda_0+\sum_i f_i\lambda_i\), and put
\[
          u_i=\lambda_0(q_i)+\sum_{h'\ne i} f_{h'}\lambda_{h'}(q_i)\pmod d .
\]
Choose \(\chi(p)\ne0\bmod p\) and \(u_i\ne0\bmod p\) whenever \(t_i>0\), retaining freedom in all \(u_i\bmod p\) for \(t_i=0\). The inertia at \(q_0\) gives the full group, \(p\) is inert, and odd degree gives total reality. At each of the two primes of \(M\) above \(q_i\), the field \(F_j\) has one prime with ramification index
\[
                e_{ij}=p^{\max(0,j-t_i)}
\]
and residue degree \(p^j/e_{ij}\). Indeed \(u_i\) gives Frobenius in the quotient by inertia, generating it whenever it is nontrivial. At the inert prime \(q_0\) ramification is total over \(M\).

\paragraph{The fixed classes.}
For \(\Gamma_j=\Gal(F_j/M)=\Gal(L_j/\Q)\) one has
\begin{equation}\label{ambig}
 |C(F_j)^{\Gamma_j}|=\prod_i e_{ij}^2,\qquad
 |C(L_j)^{\Gamma_j}|=\prod_i e_{ij}.
\end{equation}
Here is a direct ambiguous class calculation. Write \(N/B\) for either extension, \(n=p^j\), with generator \(\sigma\). A fixed class has a fixed ideal representative. Indeed \(\sigma I/I=(\alpha)\) gives norm \(\pm1\) for \(\alpha\), so adjust its sign and use Hilbert 90. Fixed ideals modulo extensions of base ideals give cyclic factors of orders the ramification indices by exponents on prime orbits. Quotienting first by extensions of principal ideals changes the count by the base class number, prime to \(p\). Fixed principal ideals modulo extensions of principal ideals identify by Hilbert 90 with
\[
 \ker(N_{N/B}:\Ocal_N^\times\longrightarrow\Ocal_B^\times)/
                  (\sigma-1)\Ocal_N^\times .
\]
Its \(p\)-part has order \(n\). The base units have order two. There are no roots of unity of order \(p\) upstairs, since \(p\) is unramified in \(N/\Q\). By the logarithmic unit embedding the real representation is the augmentation representation on a regular orbit of \(n\) real places or complex pairs. The absolute determinant of \(1-\sigma\) there is \(n\). This cancels the factor from \(q_0\), proving \eqref{ambig}. Quadratic norm and extension identify \(C(F_j)^+\) with \(C(L_j)\), since \(p\) is odd. Each sign therefore has \(\prod_i e_{ij}\) fixed classes.

\paragraph{Two tests for equality.}
For \(e_{ij}>1\) use the following ray characters of \(M\), reduced to \(\Z/e_{ij}\), written first on principal ideals prime to \(q_i\):
\[
 \rho_i^+((\alpha))=\lambda_i(N_{M/\Q}\alpha),\qquad
 \rho_i^-((\alpha))=\lambda_i(\alpha\bmod\mathfrak q_i)
                 -\lambda_i(\bar\alpha\bmod\mathfrak q_i).
\]
The units introduce no ambiguity, since \(\lambda_i(-1)=0\). On arbitrary ideals take the value on the \(h\)-th power divided by \(h\) in the target. This gives ray characters because it agrees on principal ideals. The first restricts the rational character by norm compatibility. At \(\mathfrak q_i\) the two characters agree on inertia, since their difference on principal ideals factors through the conjugate modulus and the same extension works with that modulus. Explicitly the difference \(\rho_i^--\rho_i^+\) on a principal ideal is \(-2\lambda_i(\bar\alpha\bmod\mathfrak q_i)\). At the conjugate prime their inertia signs are opposite. Restricting to \(G_{F_j}\) kills both inertias, since the corresponding inertia kernel of \(\chi\bmod p^j\) kills \(\lambda_i\bmod e_{ij}\). These are unramified characters of the indicated signs and are \(\Gamma_j\)-invariant.

Let \(P_{ij}\) be the unique prime over \(\mathfrak q_i\) in \(F_j\). Its class has order dividing \(e_{ij}\) by principality downstairs. The projections \((1\pm c)[P_{ij}]/2\) are fixed and a character of the matching sign takes its original value on that projection. Keep just the indices with \(j>t_i\). For \(h'\ne i\) the values on column \(i\) are
\[
             \rho_{h'}^\pm(P_{ij})=f_i\rho_{h'}^\pm(\mathfrak q_i)
                       \pmod {e_{h'j}}
\]
by residue degree. On the diagonal they are
\begin{equation}\label{diag}
 \rho_i^+(P_{ij})=-u_i,\qquad
 \rho_i^-(P_{ij})=-u_i-2f_i\lambda_i(\bar\pi_i\bmod\mathfrak q_i)
                          \pmod{e_{ij}}.
\end{equation}
Indeed a Frobenius lift in \(G_{F_j}\) maps to the \(f_i\)-th power of a Frobenius modulo inertia over \(M\). The relation \(\chi=0\bmod p^j\) on this lift gives \(f_i(\rho_i^++u_i)=0\bmod p^j\). Here use the unreduced plus character before dividing by \(f_i\). For the difference, evaluate the character unramified at \(\mathfrak q_i\) just described.

Modulo \(p\) the columns with \(t_i>0\) have just a nonzero diagonal entry. The remaining square blocks for \(t_i=0\) are the same at every positive layer within each sign. Their two determinants as polynomials in the free \(u_i\bmod p\) have product with coefficient one on \(\prod_{t_i=0}u_i^2\) and degree at most two in each variable. Since \(p\ge3\), successive univariate interpolation gives a choice making both determinants units, even for \(p=3\). This completes the choice of \(q_0\).

For each sign, evaluation on the fixed classes surjects onto \(\bigoplus_i\Z/e_{ij}\) by reduction modulo \(p\) and Nakayama. Its order equals the bound in \eqref{ambig} for that sign. Evaluation on the full primary group factors through coinvariants. These have the same order as invariants by kernel and cokernel of \(\sigma-1\). Hence the fixed classes already surject onto the coinvariants. On the quotient by fixed classes \(\sigma-1\) would then be surjective, impossible on a nonzero finite abelian \(p\)-group since modulo \(p\) it is nilpotent. The entire group is fixed, with the stated elementary divisors. Varying \(q_0\) changes the ramified set.
\end{proof}

\subsection{Complex multiplication and a second tower}
Let \(M,H,c,h\) be as above. Classical complex multiplication \cite[p.~7]{CM} gives \(H=M(j(\Ocal_M))\). The lattice \(\Ocal_M\) is stable under conjugation, so its invariant is real. Consequently
\[
             H^+=H^{\langle c\rangle}=\Q(j(\Ocal_M)),\quad
             [H^+:\Q]=h.
\]
The ideal description shows \(H/\Q\) is Galois and \(c\) acts by inversion on \(\Gal(H/M)\). Fix an elliptic curve \(E/H^+\) with this invariant. All endomorphisms are defined over \(H\), by their faithful action on the tangent line. Choose two distinct odd rational primes \(r_1,r_2\) inert in \(M\). Put \(D_0=\pm r_1r_2\equiv1\bmod4\) and let \(\omega\) be the associated quadratic character. Include \(r_1,r_2\) in the avoided set of Proposition~\ref{tower}. This fixes \(X=E\times E^{(D_0)}\) independently of the target \(T\).

\begin{lem}\label{CM}
Put \(O_\ell=\Ocal_M\otimes\Z_\ell\). The action of \(G_H\) on \(T_\ell E\), a free rank-one \(O_\ell\)-module, modulo the central signs factors through the projection
\begin{equation}\label{CMact}
 \Gal(M^{\mathrm{ab}}/H)\simeq
 \widehat{\Ocal}_M^\times/\{\pm1\}\longrightarrow O_\ell^\times/\{\pm1\},
\end{equation}
up to the choice of CM type and inversion by the reciprocity convention. It is unramified away from \(\ell\), and inertia above \(\ell\) maps onto the image of the corresponding local unit group of \(M\). If \(z\in G_\Q\setminus G_M\), then \(z^2\in G_H\) and \(z^2\) acts by a scalar in \(\Z_\ell^\times\).
\end{lem}
\begin{proof}
Freeness follows from complex uniformization. At a prime \(v\) of \(H\) of good reduction away from \(\ell\), Frobenius acts by a generator of the norm ideal \(N_{H/M}v\), in the CM type fixed by the differential \cite[Prop.~4.1 and Cor.~4.2]{RS}. The ray class map gives that generator modulo \(\ell^n\) up to signs, the full unit group of \(M\). The ray exact sequence and Chebotarev at each level prove \eqref{CMact}, including the assertions about inertia by reciprocity and unramifiedness of \(H/M\). This argument controls the sign quotient even at bad places.

Every element outside \(\Gal(H/M)\) in \(\Gal(H/\Q)\) has square one. For the scalar assertion it is enough to test at each finite level. In a finite normal quotient over \(\Q\) detecting that level on \(G_H\), choose a prime and a place whose Frobenius has the given image of \(z\), avoiding the finite exceptional set. The rational prime is inert in \(M\), hence principal there and split completely in \(H/M\). The square of the lift acts by a generator of the ideal of the rational prime, a rational number up to sign. This proves the assertion.
\end{proof}

At \(p\) let \(\psi,\psi^c\) be the two split CM characters of \(G_H\), interchanged by \(c\), and set
\[
           \eta=\psi^c/\psi,\qquad \theta=\eta\omega .
\]
The product \(\psi\psi^c\) is the cyclotomic character. The ratio \(\eta\) is invariant under conjugation by \(G_M\) by \eqref{CMact}, and \(\theta^c=\theta^{-1}\). For \(z\notin G_M\) we have \(\theta(z^2)=1\). At every place over a split rational prime different from \(p\), \(\theta\) is unramified with Frobenius value of infinite order. Indeed \(\omega\) is unramified there and a generator of the norm ideal and its conjugate have different ideals. Formula \eqref{CMact} justifies using that ideal even at a bad prime of the curve.

For fixed \(j,t\), put \(F=F_j,\ J=FH,\ d=p^t\) and
\[
           K=JH(\theta\bmod d),\qquad k=k_{j,t}=K^{\langle c\rangle},
\]
where the character field over \(H\) is cut out by its indicated kernel. Since \(F\cap H=M\) by degree, \(J/F\) is unramified of degree \(h\). The two primes of \(F\) above \(p\) are principal, as they extend inert principal primes in \(F/M\), and they split completely in \(J/F\).

Inertia in \(G_J\) at either prime of \(M\) over \(p\) maps onto \(\Z_p^\times\) by \(\theta\), since \(J/M\) is unramified there and one CM coordinate of the local units varies freely. Hence \(K/J\) has degree \(\varphi(d)\), cyclic and totally ramified there. Outside \(p\) it is unramified except possibly at \(r_1,r_2\), where inertia has order at most two. In particular \(K/M\) is unramified at two.

The character identities show that \(K/\Q\) is Galois. The group \(\Gal(K/F)\) is abelian and \(c\) acts on it by inversion. Indeed for \(a\in G_F\) we have \((ca)^2\in G_K\). The square belongs to \(G_F\) by stability of \(F\) and to \(G_H\) by Lemma~\ref{CM}, and \(\theta\) is trivial on it. Thus inversion is an automorphism on the indicated quotient. Finally \(K=kM\), the \(k_{j,t}\) are nested as claimed and have the asserted degrees.

\subsection{A square test for the twisted product}\label{squares}

On the product, Lemma~\ref{mixed} leaves the lattice
\(V=T_\ell E\otimes T_\ell E\otimes\omega\).
Over \(G_K\) the Weil pairing identifies its discrete dual with
\[
       A=(\End_{\Z_\ell}(T_\ell E)\otimes\Q_\ell/\Z_\ell)\otimes\omega.
\]
The image of \(G_K\) is abelian by complex multiplication. For every \(z\notin G_M\) with \(z^2\in G_K\), the action on \(A\) of \(z^2\) is trivial on the \emph{entire} divisible module by Lemma~\ref{CM}. The same holds after scalar extension and on the CM summands.

\begin{lem}\label{square}
For this module or any of these summands, write \(R\) for the action. A continuous cocycle \(b\) of \(G_K\) locally a coboundary everywhere satisfies
\[
                  b(z^2)=0\quad(z\notin G_M,\ z^2\in G_K).
\]
If \(u\in G_K\) and \(R(u)-1\) is surjective, we can normalize \(b(u)=0\) by subtracting a coboundary. Then
\begin{equation}\label{normal}
                   (R(u)-1)b(g)=0\quad(g\in G_K).
\end{equation}
\end{lem}
\begin{proof}
Take the normal core over \(\Q\) of the open zero subgroup of the cocycle in \(G_K\). By Chebotarev, in the resulting finite quotient choose a good rational prime and a place with Frobenius image equal to that of \(z\). Its residue degree in \(K\) is two. The square of the actual lift acts trivially, so local triviality makes the cocycle zero on that square. Its value is \(b(z^2)\) by the choice of quotient. Triviality only on the finite values of the cocycle would not justify this step.

For \(g^c=cgc^{-1}\), use \(z=cg\) to obtain
\[
        R(g^c)=R(g)^{-1},\qquad b(g^c)=-R(g)^{-1}b(g).
\]
After normalization \(b(u^c)=0\). Computing \(b((ug)^c)\) using this identity and also as \(b(u^cg^c)\), and using commutativity of the action, gives \eqref{normal}.
\end{proof}

\subsubsection{Eliminating all other primes}
For odd \(\ell\ne p\) choose \(r_i\ne\ell\). In \(G_J\) take an inertia element over \(r_i\) with \(\omega=-1\) and one over \(p\) with \(\eta=-1\bmod d\). These exist by \eqref{CMact} and unramifiedness of \(J/M\) at these places. Their product \(u\) belongs to \(G_K\) since \(\eta\) is unramified over \(r_i\) and \(\omega\) over \(p\). Both act by scalars on \(T_\ell E\), by the sign quotient. Thus \(R(u)=-1\) on the entire mixed dual even when \(\ell\) ramifies in \(M\). Equation \eqref{normal} implies \(b=0\). By Proposition~\ref{dual} we get zero over \(K\), and restriction followed by trace gives zero over \(k\) since \([K:k]=2\).

At \(\ell=2\) extend coefficients to \(O_2\), unramified quadratic over \(\Z_2\). This commutes with cohomology and \eqref{lim} and detects vanishing by a basis. The splitting
\(O_2\otimes_{\Z_2}O_2=O_2\times O_2\)
is integral, and its trace dual is integral. At \(\ell=p\) we already have the two CM lines over \(\Z_p\). Over \(G_K\) the tensor of the two Tate modules decomposes into four lines. The two equal-index tensors form one pair exchanged by \(c\), and the two opposite-index tensors form another. Each pair over \(k\) is induced from one of its lines over \(K\), using the coset representatives \(1,c\), even if the characters in the pair coincide. Thus Shapiro at each level and the derived limit give one term of each kind. There is no averaging by two at the dyadic prime.

The opposite-index dual has action \(\omega\). A locally trivial class restricts to the zero homomorphism on \(\ker\omega\) by Chebotarev over the field killing the sign. If the action has order two, its first cohomology on this divisible group is zero by surjectivity of doubling. This disposes of the opposite-index pairs at both primes. For the equal-index dual at two, the action is a ratio of conjugate CM characters times \(\omega\). Inertia over two acts modulo two through a group of order three. Indeed \(K/M\) is unramified there and taking the ratio with the conjugate on \(\F_4^\times\) is an automorphism, by \eqref{CMact}. Hence \(R(u)-1\) can be chosen invertible. Lemma~\ref{square} and Proposition~\ref{dual} complete the vanishings.

\subsubsection{Descent of the selected line}
Take the equal-index tensor with lattice \(\Z_p(1)\theta^{-1}\), whose discrete dual is \(A=(\Q_p/\Z_p)\theta\). We claim
\begin{equation}\label{descent}
       \supp_K(A)\simeq \Hom(C(F)^-,A[d]),\qquad d=p^t.
\end{equation}
The target \(A[d]\) on the right is used as an additive group. No extension of \(\theta\) to \(G_M\) is needed.

Fix a place over \(p\). On the corresponding decomposition group in \(G_K\) the image of \(\theta\) is \(1+d\Z_p\). Choose \(u\) with \(v_p(\theta(u)-1)=t\). Normalizing \(b\) as in Lemma~\ref{square} gives \(d b=0\). This normalized representative is unique, since an element of \(A\) fixed by \(u\) belongs to \(A[d]\) and is therefore fixed by \(G_K\). The representative is additive and locally zero on the chosen decomposition group by the same argument applied to its local coboundary.

The character is anti-invariant under \(c\) on arguments. More generally for \(a\in G_F,\ g\in G_K\), both \((ca)^2\) and \((cag)^2\) are in \(G_K\). Their values under \(b\) are zero. Expanding \((cag)^2=((ca)g(ca)^{-1})(ca)^2g\) and using additivity shows that conjugation by \(ca\) changes the sign of \(b\). Thus \(b\) is invariant under \(G_F\). The two primes of \(F\) above \(p\) are exchanged by \(c\), so \(b\) is zero on every decomposition group over \(p\). Away from \(p\) it is unramified: the possible sign inertia is trivial on \(G_K\) because its image is one modulo \(d\) and \(p\) is odd. Local triviality now implies vanishing on inertia.

Extend \(b\) to \(b_J:G_J\to A[d]\) killing the chosen decomposition group in \(G_J\). Indeed \(G_J\) is the product of \(G_K\) and that group by total ramification, and the prescribed homomorphism on \(G_K\) vanishes on their intersection and is invariant. Continuity follows from the quotient topology of the product map of compact groups. The sum \(b_J+b_J^c\) factors through \(\Gal(K/J)\), where conjugation is inversion, and is \(c\)-fixed. Hence it is zero. For \(a\in G_F\) the difference \(b_J^a-b_J\) also factors through \(\Gal(K/J)\). This quotient has trivial conjugation action of \(G_F\) since \(\Gal(K/F)\) is abelian. Thus the differences define a homomorphism
\[
    \Gal(J/F)\longrightarrow\Hom(\Gal(K/J),A[d]).
\]
This vanishes by \(p\nmid h\). By invariance and anti-invariance \(b_J\) kills every decomposition group over \(p\). It extends uniquely to an additive character \(b_F\) by prime-to-\(p\) inflation-restriction for trivial coefficients, retaining the anti-invariance. The primes over \(p\) split in \(J/F\), so \(b_F\) vanishes there. It is unramified elsewhere, since \(b\) is and inertia in \(K/F\) away from \(p\) has order at most two.

Conversely, take an unramified anti-character of \(G_F\) with values in \(A[d]\). It vanishes at the principal primes over \(p\). At a rational prime inert or ramified in \(M\), every prime of \(F\) above it is fixed by \(c\), since the local degrees in \(L_j/\Q\) are odd. Hence the character vanishes there too. At a remaining split prime its restriction to \(G_K\) is an unramified coboundary with coefficients in \(A\), since \(\theta(\Fr)-1\) is surjective on \(A\) by the infinite-order assertion, also after any positive power of Frobenius. These maps are inverse by uniqueness of normalization and extension. Class field theory now proves \eqref{descent}.

\begin{proof}[Conclusion of Theorem~\ref{surface}]
The group in \eqref{descent} is finite. Its dual is isomorphic to \(C(F)^-/p^tC(F)^-\), by duality for finite abelian groups and a choice of identification of the coefficient line. For the selected line the decomposition group over \(p\) realizes the entire image \(1+d\Z_p\) of \(\theta\), hence also its image at every finite level. Thus \(\supp_K(A[p^n])=0\) for every \(n\) by Proposition~\ref{dual}. Use Propositions~\ref{dual} and \ref{tower} and the preceding vanishings. Since the varying \(L_s\) are contained in \(k_{s,s}\), the top fields cannot form a finite set.
\end{proof}

\begin{ex}[A totally real sextic field]\label{six}
The single surface over \(\Q\) defined by
\[
 E:\ y^2+y=x^3-x^2-7x+10,\qquad X=E\times E^{(-91)}
\]
works for every odd prime split in \(M=\Q(\sqrt{-11})\). Indeed \(j=-32768\), the CM discriminant is \(-11\) \cite{LM}, the class number is one, and \(7,13\) are inert. Take \(p=3,\ s=j=t=1,\ T=\Z/3\) in the construction, with \(q_1=31,\ q_0=43\). The element \(\pi_1=1+3(1+\sqrt{-11})/2\) has norm 31 and trace 5. The prime 43 is inert. Define the two characters by
\[
 x^{10}=5^{\lambda_1(x)}\pmod{31},\qquad
 x^{14}=6^{\lambda_0(x)}\pmod{43}.
\]
The bases have order three. Direct exponentiation gives
\(\lambda_1(3)=2,\ \lambda_1(5)=1,\ \lambda_0(3)=\lambda_0(31)=2\).
Thus \(\chi(3)=1\bmod3\), and \eqref{diag} gives \(1,2\) in the two signs. Let \(L\) be the cubic cut out by \(\lambda_0+\lambda_1\). Modulo three the CM ratio is the determinant on \(G_M\), since the two units each square to one. Multiplication by the character of \(\sqrt{-91}\) gives the character of \(\sqrt{273}\). Consequently the chosen field is \(L(\sqrt{273})\). Our formula gives \(\Z/3\) at three and zero at every other prime. The small computations check the input conditions, while the group calculation uses the proof.
\end{ex}

\section*{Contributions and AI use}
\begingroup\hyphenpenalty=10000\exhyphenpenalty=10000\emergencystretch=1.5em
\noindent Dr Raj Kadiwar initiated and directed the research programme, established its objectives and commissioned independent critical assessments of the mathematical arguments.\par
\smallskip\noindent OpenAI Codex using GPT-6.3 Astra developed the proofs, wrote and typeset the paper. Separate Codex investigations contributed character constructions, CM calculations, transfer formulas, examples and review. Checks prompted corrections at real places and at two.\par
\smallskip\noindent Anthropic Claude Fable 5.2 explored localization and class groups and returned partial comments on duality. Google Gemini 4 Neon questioned local conditions and dimension in an earlier draft. Both later examined selected anonymized arguments independently. Claude tested limits, local lattices and transfer. Gemini tested supports, strict local conditions, geometry and the appendix. Codex checked conditional identities on inverse systems, squares, dyadic sums and unequal levels in Lean with Mathlib.\par
\smallskip\noindent The author has reviewed the manuscript but has not personally verified every technical proof. Independent specialist verification and full formal verification remain outstanding.
\par\endgroup

\par\addvspace{1.4\baselineskip}
\noindent\begin{minipage}{\linewidth}
\footnotesize\raggedright
\textsc{Dr Raj Kadiwar}\enspace\textperiodcentered\enspace Independent Researcher, London, United Kingdom\par
\href{mailto:\CorrespondenceEmail}{\CorrespondenceEmail}\enspace\textperiodcentered\enspace
\href{\ResearcherORCID}{ORCID 0009-0004-8999-0262}\par
\smallskip
This preprint and its \LaTeX{} source are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Third-party material is excluded.\par
\end{minipage}
\end{document}